\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{tikz}
\usepackage[unicode,hidelinks]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Zh}{\widehat{\mathbb Z}}
\newcommand{\Int}{\operatorname{Int}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\A}{\widehat{\mathbb Z}^{\times}}
\title{The integral Galois pieces of Grothendieck's signed modular filtration have the ranks of the Deligne--Ihara Lie algebra}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}
\date{10 December 2026}
\hypersetup{pdftitle={The integral Galois pieces of Grothendieck's signed modular filtration have the ranks of the Deligne-Ihara Lie algebra},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}}
\begin{document}
\maketitle
\begin{abstract}
The arithmetic graded pieces of Grothendieck's cusp-normalized signed modular filtration are free modules over the profinite integers, with the ranks of the rational Deligne--Ihara Lie algebra. In each odd degree at least three, one Galois element has nonzero outer class at every prime. We lift local classes through Drinfeld's braid action, separate cyclotomic weights and apply Brown's freeness theorem. For the full signed automorphism group the graded pieces are the additive profinite integers in degrees three, five and eight, and vanish in degrees two, four and six. The strict automorphism image at class two is the same affine group as at class one, with central displacement $(1-\mu^2)/24$ for its multiplier $\mu$. All relative pro-$\ell$ and continuous prounipotent actions on Fermat covers jointly detect the quotient in which the geometric commutator subgroup is pronilpotent.
\end{abstract}

\section{The strict modular question}
In the lower central filtration of the signed modular Galois action, one can recover the rank of every arithmetic graded piece over the profinite integers from its rank at any single prime. Grothendieck marks the cusp and the two elliptic conjugacy classes in the profinite modular group in \cite[vol.~C3, \S49, folios 568, 570 and 577 verso--578]{Marche}. His Fermat example \cite[vol.~C4, \S51, folios 664--669]{Marche} uses finite abelian covers of the geometric free group. We ask how far an automorphism can remain invisible on the successive lower central quotients of that free group, and which quotient is detected by all local relative completions of the covers.

Put $C=\widehat{\mathrm{SL}_2(\Z)}$. It is the profinite completion of the amalgam generated by $\rho,\sigma$ with $\rho^6=1$ and $\rho^3=\sigma^2=\omega$. Put
\[
 e_0=\sigma\rho,\qquad e_1=\rho\sigma,\qquad x=\omega e_0^2,\qquad y=\omega e_1^2 .
\]
The closed subgroup $F=\langle x,y\rangle^{\mathrm{cl}}$ is free profinite of rank two and has index twelve. Indeed the word identities
\[
 R(x)=y,\quad R(y)=x^{-1}y^{-1},\quad S(x)=y,\quad S(y)=x,
 \qquad R=\Int(\rho),\quad S=\Int(\sigma)
 \tag{1}\label{actions}
\]
follow from the amalgam or its standard integral matrices. Setting $x=y=1$ gives the dicyclic quotient $H$ of order twelve, with $\sigma\rho\sigma^{-1}=\rho^{-1}$. On the discrete amalgam tree \cite[Ch.~I, \S\S3--4]{SerreTrees} the kernel acts freely, with six edges and five vertices in its quotient, so it has rank two. Its finite-index topology is full, by the finite-core argument.

Write $\gamma_d$ for the closed lower central series of $F$, starting with $\gamma_1=F$. The source $D$ consists of continuous $u\in\Aut C$ such that, for some $\mu\in\A$,
\[
 u(e_0)=e_0^\mu,\qquad u(\rho)\sim\rho^{\epsilon_3(\mu)},\qquad
 u(\sigma)\sim\sigma^{\epsilon_2(\mu)} .
\]
Here the signs are the representatives $\pm1$ of the residues modulo 3 and 4, respectively, and $\sim$ denotes conjugacy in $C$. Define $J_d=\ker(D\to\Aut(C/\gamma_d))$ for $d\ge2$ and $M_d=J_d/J_{d+1}$. Thus $M_d$ records the new strict displacement detected at class $d$. For each prime $\ell$ its projection means its image in $(\gamma_d/\gamma_{d+1})\otimes_{\Zh}\Z_\ell$ by the injection in Theorem~\ref{t:graded}.

\begin{theorem}\label{t:graded}
The map $u\mapsto u(\rho)\rho^{-1}$ embeds $M_d$ as a closed subgroup of the degree-$d$ part of the free Lie ring on $x,y$ over $\Zh$. For every odd $d\ge3$ there is a single Galois element acting through $J_d$ with nonzero degree-$d$ outer class at every prime. In particular its strict displacement projects nontrivially at every prime. One has
\[
 M_2=M_4=M_6=0,\qquad M_3\simeq\Zh,\qquad M_5\simeq\Zh
\]
as topological abelian groups. The isomorphisms do not determine the indices in the individual local lattices.
\end{theorem}

\begin{theorem}\label{t:two}
The strict images of $D$ on $C/\gamma_2$ and $C/\gamma_3$ project isomorphically to one another and are $\Zh\rtimes\A$, with $(r,\mu)(s,\nu)=(r+\mu s,\mu\nu)$. Let $c=[x,y]=xyx^{-1}y^{-1}$ and $k=(\mu-1)/2$. The unique class-two lift of the class-one simultaneous scaling of $e_0,e_1$ has
\[
 \rho\longmapsto c^{t}y^k\rho,\qquad
 \sigma\longmapsto c^{t}\omega^k\sigma,\qquad
 t=(1-\mu^2)/24 .
\]
In particular $e_1\mapsto c^{2t}e_1^\mu$. Simultaneous pure powering of $e_0,e_1$ lifts to this strict class-two image precisely when $\mu^2=1$.
\end{theorem}

The class-one image, the finite-group detection criterion, the continuity of the relative actions, and the class-two kernel equality $J_2=J_3$ (whose proof notes that the pure conjugator of $\rho$ has zero abelianization and $R$ has determinant one) first appeared in earlier unpublished notes (see Authorship and license); a related class-two vanishing for the multiplier-one three-cycle is \cite[Lemma~7(c)]{Relations}. Theorem~\ref{t:two} gives the individual lifts at every multiplier and the exact criterion for pure powering. The coefficient $24$ has a classical arithmetic counterpart in the abelianized path cocycle of the punctured line; Ihara gives the power series with Anderson, Coleman, Deligne, Kaneko and Yukinari credited in \cite[\S6.3, theorem, p.~115]{IharaICM}. Wickelgren extracts the quadratic coefficient for the path cocycle in \cite[\S12.5.2, (12.35), author version pp.~32--34]{Wick}. We obtain the displayed displacement for every element of the full signed source by a cube in the modular group. The higher-degree upper bound uses Deligne and Ihara's invariant calculation as presented by Drinfeld \cite[\S6, Proposition~6.2, pp.~857--859]{Drinfeld}. Its local arithmetic lower input is Ihara's nonzero odd classes, in the filtration and Tate characters specified by Hain and Matsumoto \cite[(1)--(3), pp.~119--121, and Remark~8.6]{HM}. The extra condition here is to lie in $J_d$ at \emph{all} primes before projecting at one prime. Section~\ref{s:odd} gives the integral construction. Brown's freeness theorem identifies every resulting arithmetic rank (Corollary~\ref{c:eight}). Section~\ref{s:families} identifies the joint kernels on Fermat covers.

\section{The actual image through class two}
The cusp subgroup is $\Zh$, since $e_0$ maps to a unipotent matrix of order $m$ modulo every $m$. In $C^{\mathrm{ab}}=\Z/12$, the classes of $\rho,\sigma,e_0,\omega$ are $-2,3,1,6$. This forces the signs from the multiplier, and the cusp determines the multiplier from the automorphism. The group $D$ is closed in the profinite automorphism group times $\A$ by compactness of the conjugacy classes. Its elements fix $\omega$ and send $x$ to $x^\mu$, hence preserve its closed normal closure $F$ and its characteristic subgroups.

For clarity, we recall the class-one calculation. On the ordered basis $x,y$ of $F^{\mathrm{ab}}$, (1) gives
\[
 R=\begin{pmatrix}0&-1\\1&-1\end{pmatrix},\qquad
 S=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad P=SR .
\]
In $\Delta=C/\gamma_2$ the formulas $s_\mu(\rho)=y^k\rho$, $s_\mu(\sigma)=\omega^k\sigma$ respect the presentation: $1+R+R^2=0$, so the cube and square both give $\omega$. They send $e_0,e_1$ to their $\mu$th powers and $x,y$ to their $\mu$th powers. Since $e_0^{-1},e_1^{-1}$ generate, the scalings multiply and invert as the units do. An actual $u$ on $H=C/F$ sends $\rho$ to $\rho^{(-1)^p}$, $p=0,1$. Its value on the cusp determines its value on $\sigma$, and $y=\rho x\rho^{-1}$ gives the matrix $\mu P^p$ on $F^{\mathrm{ab}}$. Thus $\Int(e_0^{-p})u s_\mu^{-1}$ is the identity on $H$ and on the vector subgroup and fixes the cusp. Its displacements $a\rho,b\sigma$ satisfy $(1+S)b=0$ and $b+Sa=0$, so $a=b=(q,-q)$. These are exactly the displacements of $\Int(x^q)$. We obtain $\Int(e_0^r)s_\mu$ with $r=p+2q$. The cusp detects $\mu$, the matrix detects the parity of $r$, and the displacement detects $q$.

All multipliers occur already in the arithmetic braid action described in \S\ref{s:odd}. Equivalently, a rational tangent to $\mathbf P^1-\{0,1,\infty\}$ at infinity gives exact powering of its based meridian and conjugate powering at the other two. The arithmetic sequence is SGA~1, IX.6.1 and IX.6.4 \cite[pp.~195--196]{SGA}; the tangential fibre functor comes from Deligne \cite[\S\S15.13--15.18, pp.~237--239]{Deligne}. Quotient the two finite meridians by their cube and square. This gives $B=C_3\widehat *C_2$, with the chosen cusp their product. The lift $C=B\times_{\Z/6}\Z/12$ uses abelianization on $B$ and reduction on $\Z/12$: the kernel $\langle\omega\rangle$ of $C\to B$ maps injectively to $\Z/12$ and toggles the two lifts. Multiplication by the cyclotomic character in the second coordinate selects the required signed torsion lifts. The cyclotomic character is onto $\A$. Composing with an actual inner cusp power gives every $(r,\mu)$ in the quotient. A section back to $D$ is unnecessary.

\begin{proof}[Proof of Theorem~\ref{t:two}]
The class-two commutator group is $\Zh c$ and $R(c)=c$, $S(c)=c^{-1}$. For a lift of $s_\mu$ write the two unknown displacements as $c^t y^k\rho$ and $c^h\omega^k\sigma$. Exactness at $e_0=\sigma\rho$ forces $h=t$. In the free class-two group $yx=c^{-1}xy$. Applying (1) twice gives
\[
 (y^k\rho)^3=y^k(x^{-1}y^{-1})^k x^k\,\omega
             =c^{k(k+1)/2}\omega .
\]
The formula for integral $k$ extends continuously to $\Zh$. Since $\omega$ is fixed, $3t=-k(k+1)/2$. This gives the stated $t$, and $\mu^2-1\in24\Zh$ since units square to one modulo eight and modulo three. Torsion freeness gives uniqueness. Multiplying the two images in the opposite order gives $c^{2t}e_1^\mu$. In particular the kernel of projection on actual images is trivial, by taking $\mu=1$, and the quotient image supplies existence and its group law. For instance, take $\mu_2=5$ and $\mu_p=1$ for odd $p$. Then $t_2=-1$ and the extra factor at the second cusp is visible.
\end{proof}

\section{The integral upper bound}
Write $L_d$ for the degree-$d$ part of the free integral Lie ring on $X,Y$, tensored with $\Zh$. We use $\gamma_d/\gamma_{d+1}=L_d$. Here is one way of checking the completion in that identification. Discrete iterated commutators are dense in the closed lower central subgroups, and the integral Magnus--Witt theorem gives a surjection $L_d\to\gamma_d/\gamma_{d+1}$ \cite[Part I, Ch.~IV, Theorem~6.1 and Corollary~6.2, p.~24]{Serre}. Map $x,y$ to $1+X,1+Y$ in the units of the noncommutative tensor algebra over $\Zh$ truncated above degree $d$. Its subgroup of units with constant term one is profinite, so the map extends to $F$. The first term of a group commutator is the Lie bracket of its first terms. The composite in degree $d$ is the usual inclusion of the free Lie ring in the tensor algebra \cite[Ch.~IV, Theorem~4.2, pp.~20--21]{Serre}; the Hall basis gives this inclusion over each $\Z_\ell$. This proves injectivity as well. The distinction between the graded groups and the full group matters for the quadratic coefficient above. In \cite[(12.11), p.~8, and \S12.5.2, p.~33, author version]{Wick} the Magnus map on the full free profinite group is called injective. Its augmentation-one target is pronilpotent: reduction in degree and modulo a prime power gives finite groups of prime-power order, and these truncations separate the series. A closed subgroup is pronilpotent, whereas $F$ maps onto $S_3$. Thus the full map has kernel. The coefficient comparisons (12.35)--(12.36) there use only degree two, where the inclusion just proved applies.

For $u\in J_d$ write $u(\rho)=w\rho$. Then $w\in\gamma_d$, $u(e_0)=e_0$ and $u(x)=x$. Indeed $J_d\subset J_2$, where the class-one multiplier is detected. From $\rho x\rho^{-1}=y$ we have $u(y)=wyw^{-1}$. Thus $u$ acts trivially on $F/\gamma_{d+1}$. It follows that
\[
 \delta_d:J_d\longrightarrow L_d,\qquad u\longmapsto w\bmod\gamma_{d+1},
 \tag{2}\label{delta}
\]
is an additive continuous homomorphism. Its kernel is precisely $J_{d+1}$, since $\sigma=e_0\rho^{-1}$. Denote its value by $a$. The cube relation gives $(1+R+R^2)a=0$. The displacement at $\sigma$ is $-Sa$; its square relation gives $(1+S)a=0$. The action of $R,S$ on the graded ring factors through $S_3$, acting on $X,Y,-X-Y$ by permutations.

The third cusp gives the remaining relation. Put $z=R(y)=x^{-1}y^{-1}$. On one hand $u(z)=(wR(w))z(wR(w))^{-1}$. On the other hand $u(z)=x^{-1}wy^{-1}w^{-1}$. Taking the first difference from $z$ in degree $d+1$ gives
\[
 [a+Ra,X]+[Ra,Y]=0 .
 \tag{3}\label{bracket}
\]
Indeed the first expression contributes $[a+Ra,-X-Y]$ and the second $[a,-Y]$. The relation shows that
\[
 X\otimes(a+Ra)+Y\otimes Ra
 \in \ker\{L_1\otimes L_d\longrightarrow L_{d+1}\}^{S_3}.
 \tag{4}\label{invariant}
\]
The two torsion relations give invariance directly using $SRS=R^{-1}$; the coefficient of $Y$ recovers $Ra$, hence $a$. Formula \eqref{invariant} applies to the actual integral source. In characteristic zero its target is exactly the invariant kernel used in the proof of Deligne--Ihara's dimension formula \cite[\S6, Proposition~6.2, p.~858]{Drinfeld}. The dimensions in degrees $2,3,4,5,6$ are $0,1,0,1,0$. In degree eight the same table gives one. Since $L_d$ has no torsion, these give integral vanishing in the three even degrees and a rank-at-most-one bound locally in degrees three and five. In degree three a generator of the possible rational line is $[[X,Y],X]+[[X,Y],Y]$: $R$ cycles the three peripheral classes, while $S$ negates $[X,Y]$ and exchanges $X,Y$.

\section{Odd weights with all lower global displacements zero}\label{s:odd}
Ihara's nonvanishing is an assertion about the \emph{outer} action on one pro-$\ell$ free group. To use it for the strict filtration \eqref{delta}, one needs an actual action on $C$ and a way to kill the shallower displacements at every prime without destroying the one seen at $\ell$. For the first step we use Drinfeld's Galois action on braids. For the second, conjugation by an element of non-torsion local cyclotomic character gives distinct eigenvalues in the finitely many relevant degrees.

Let $b_1=e_0^{-1}$ and $b_2=e_1^{-1}$. They are the images of the two braid generators, with $\rho=b_1b_2$ and $\sigma=(b_1b_2b_1)^{-1}$; in particular $C=\widehat B_3/\overline{\langle (b_1b_2)^6\rangle}$. This follows also by substituting the words in the two presentations. In Drinfeld's profinite braid action, a Galois element with pair $(\chi,f)$ takes
\[
 b_1\longmapsto b_1^\chi,\qquad
 b_2\longmapsto f(b_1^2,b_2^2)^{-1}b_2^\chi f(b_1^2,b_2^2).
 \tag{5}\label{braid}
\]
It sends $(b_1b_2)^3$ to its $\chi$th power. See Drinfeld \cite[(4.13)--(4.14) and the profinite construction, pp.~845--847]{Drinfeld} and the explicit statement of his theorem in Lochak, Nakamura and Schneps \cite[Theorem~2.1, p.~2]{LNS}. In the central quotient $B=C/\langle\omega\rangle$, the two elliptic elements have orders three and two. Herfort and Ribes prove that every torsion element of a free profinite product is conjugate into a factor \cite[Theorem~A, p.~155]{HR}. The orders identify the factors. The additive class in $C^{\mathrm{ab}}=\Z/12$ selects the signed power and excludes the other central lift. Thus \eqref{braid} gives elements of $D$. Since $f$ belongs to the closed commutator group and $b_1^2=\omega x^{-1}$, $b_2^2=\omega y^{-1}$, its conjugator is $f(x^{-1},y^{-1})\in F'$. It follows that this arithmetic element has class-one image $s_\chi$. On the free generators $x^{-1},y^{-1}$ of $F$, restriction of \eqref{braid} is precisely the usual Galois action on the punctured line: it powers the first and conjugates the power of the second by the same $f$. Schneps identifies this strict formula with the tangential lift of the geometric outer action \cite[\S3, p.~199]{Schneps}. Thus restriction gives the local outer action in Ihara's filtration.

Let $F_\ell$ be the free pro-$\ell$ quotient of $F$ and $I_\ell^d$ the kernel of the Galois action on $\Out(F_\ell/\gamma_{d+1}(F_\ell))$. For each odd $j\ge3$, the quotient $I_\ell^j/I_\ell^{j+1}$ tensored with $\Q_\ell$ contains a nonzero class of Tate character $\chi_\ell^j$. Ihara constructed the classes in \cite{Ihara}. Their nonvanishing in every odd degree and their Galois characters are given in the open statement and argument of Hain and Matsumoto, \cite[(1)--(3), pp.~119--121, and Remark~8.6, p.~151]{HM}. In particular one may choose $g\in I_\ell^j$ with nonzero rational class. In degree $j$ the whole rational quotient has this same character: its classes inject into degree-$j$ outer derivations, which send degree one to degree $j+1$, and the cyclotomic action on $H_1(F_\ell)$ is scalar. Equivalently, the generators of the rational graded Lie algebra in \cite[p.~120]{HM} have their indicated Tate weights and brackets add weights.

Let $h$ be complex conjugation. Replacing $g$ by $hgh^{-1}g^{-1}$ makes the full cyclotomic character trivial. Its local class is multiplied by $(-1)^j-1=-2$, nonzero even over $\Q_2$. Hence its strict action belongs to $J_2$ by \eqref{braid}. Choose another Galois element $s$ with $\chi(s)=\mu$, whose $\ell$-component has infinite order, for example $1+\ell$. Suppose that the strict action of $b\in I_\ell^j$ now lies in $J_d$ for some $2\le d<j$. Replace $b$ inside $G_\Q$ by
\[
 b_{\mathrm{next}}=sbs^{-1}b^{-\mu^d}.
 \tag{6}\label{elim}
\]
The profinite power is taken in the closed procyclic subgroup generated by $b$. It preserves $I_\ell^j$. On \eqref{delta}, conjugation by $s$ multiplies by $\mu^d$. Indeed $s^{-1}(\rho)\in F\rho$ by its class-one formula. The element $b$ fixes $F$ modulo $\gamma_{d+1}$, conjugation by $F$ fixes $L_d$, and $s$ acts by $\mu$ on $F^{\mathrm{ab}}$ and hence by $\mu^d$ on $L_d$. Thus \eqref{elim} cancels the entire $\Zh$-valued displacement and its strict action lies in $J_{d+1}$. In the local rational outer quotient of degree $j$, the class of $b_{\mathrm{next}}$ is $(\mu_\ell^j-\mu_\ell^d)$ times the previous class. This factor is nonzero.

After finitely many steps the strict action belongs to $J_j$ and retains nonzero local outer class in degree $j$. If its $\delta_j$ had zero $\ell$-component then $w$ in $u(y)=wyw^{-1}$ would lie in $\gamma_{j+1}(F_\ell)$. As $u(x)=x$, the strict action on $F_\ell/\gamma_{j+2}(F_\ell)$ would be trivial, contradicting the nonzero outer class. For a fixed odd $j$ the choices at the different primes can be realized by a single Galois element. Let $K$ be the preimage of $J_j$ in $G_\Q$. Its displacement image $A=\delta_j(K)$ is compact and additive, hence a closed $\Zh$-submodule of $L_j$ by continuity of multiplication. Choose a displacement $a_\ell$ just constructed at each prime. The finite sums of its chosen local components, selected by the prime idempotents of $\Zh$, converge in $A$ to a vector with all those components. Lift it to $K$. Its degree-$j$ outer action at $\ell$ depends only on the chosen component: on $X$ the first change is zero and on $Y$ it is the bracket of that component with $Y$, modulo inner derivations. The resulting single Galois element therefore has nonzero outer class at all primes.

Finally a closed additive subgroup of $L_j$ is a $\Zh$-submodule, since integral multiples are dense among profinite multiples. The prime idempotents and compactness identify it with the product of its local projections. For $j=3,5$ each projection is a nonzero closed subgroup of a rank-one $\Z_\ell$-lattice by \eqref{invariant}, hence abstractly $\Z_\ell$. This proves Theorem~\ref{t:graded}. The local sublattice can be proper, and the product assertion gives no bound on its global index.

\begin{corollary}\label{c:eight}
Let $K_j$ denote the preimage of $J_j$ in $G_\Q$ under the braid action. For each $j\ge2$ put $r_j=\dim_{\Q}\mathfrak f_j$, where $\mathfrak f$ is the free graded Lie algebra on one generator in each odd degree $3,5,7,\ldots$. There are topological isomorphisms
\[
 K_j/K_{j+1}\ \simeq\ \Zh^{\,r_j}.
\]
For every $\ell$, passage to the local outer action identifies the rationalization of its $\ell$-component with $(I_\ell^j/I_\ell^{j+1})\otimes\Q_\ell$. In particular $M_j$ has local rank at least $r_j$ and $M_8\simeq\Zh$.
\end{corollary}
\begin{proof}
Write $A_j=\delta_j(K_j)$. Its $\ell$-component maps to the local outer graded piece: every element of $K_j$ fixes $x$ and conjugates $y$ by an element of $\gamma_j$, so it belongs to $I_\ell^j$. On the associated Lie algebra its first change is the outer class of the derivation $X\mapsto0$, $Y\mapsto[a,Y]$, for $a$ the local component of the displacement. This gives a linear map after tensoring with $\Q_\ell$. Here inner automorphisms give inner derivations in that degree. Indeed if conjugation is trivial in lower degrees, any lower leading component of its conjugator would commute with both $X$ and $Y$, and hence vanish.

This map is injective. If its derivation is inner, with homogeneous generator $v$ of degree $j$, the change at $X$ gives $[v,X]=0$. In the free associative algebra the only homogeneous elements commuting with $X$ are multiples of $X^j$, by comparing words. A Lie element of degree $j\ge2$ vanishes on setting $Y=0$, so $v=0$. Now $[a,Y]=0$ gives $a=0$ by the same argument. To prove surjectivity use the element $s$ of \eqref{elim} also in the first commutator, in place of complex conjugation. It kills the full multiplier and multiplies the local degree-$j$ class by $\mu_\ell^j-1$. The successive factors $\mu_\ell^j-\mu_\ell^d$ for $2\le d<j$ are nonzero in even and odd degree alike. Every local class therefore has a nonzero scalar multiple in the image. Tensoring gives the asserted isomorphism.

By Brown's theorem on the Deligne--Ihara conjecture \cite[\S\S2.1, 2.3, Conjecture~1 and Theorem~2.1 with its $\ell$-adic consequence, pp.~2--4]{Brown}, the dimension is $r_j$ for every prime. A closed submodule of the finite free local Lie lattice is free over $\Z_\ell$. Taking the product of its local projections thus identifies $A_j$ with $\Zh^{\,r_j}$. Its defining map on $K_j$ has kernel $K_{j+1}$. In weight eight the bracket of the free generators of weights three and five spans a line, and Drinfeld's table \cite[Proposition~6.2 and the following table, pp.~858--859]{Drinfeld} bounds the full signed rank by one. This proves the final assertion. The arithmetic module isomorphism specifies neither an integral generator nor the index of the arithmetic image in any chosen lattice.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.03cm,y=.73cm,every node/.style={inner sep=2pt},>=stealth]
\node at (0,1.4) {$d$}; \node at (0,0.6) {$M_d$};
\foreach \x/\j/\v in {1/2/0,2/3/\Zh,3/4/0,4/5/\Zh,5/6/0,6/7/{\ne0},7/8/\Zh}{
 \node at (\x,1.4) {$\j$}; \node at (\x,.6) {$\v$};}
\draw (.5,1.02)--(7.5,1.02);
\end{tikzpicture}
\caption{Strict displacements in the lower central filtration of the geometric free group. The nonzero entry at seven records a lower bound. At three, five and eight the adelic group is abstractly $\Zh$; its local index in an integral ambient line is not specified. The Fermat level $n$ instead specifies a cover of degree $n^2$.}
\end{figure}

\section{Which finite groups the relative completions detect}\label{s:families}
The closed Fermat subgroup $F_n$ is the kernel of $F\to(\Z/n)^2$ sending $x,y$ to the standard basis; $H_n=C/F_n$. Its free profinite rank is $n^2+1$ by the Schreier formula \cite{Schreier}. This filtration comes from abelian covering degree, whereas $\gamma_d$ measures nilpotence class inside $F$. For $m$ divisible by $n$ we have $F_m\subseteq F_n$. Write $O^\ell(P)=\ker(P\to P^{(\ell)})$ for the maximal pro-$\ell$ quotient kernel of any profinite group $P$, and $O^{\mathrm{nil}}(P)=\bigcap_\ell O^\ell(P)$ for its pronilpotent residual. A pronilpotent group is an inverse limit of finite nilpotent groups, equivalently a product of its pro-Sylow subgroups.

\begin{theorem}\label{t:relative}
For each fixed $a\ge1$ and each fixed prime $\ell$ there are exact intersection formulas
\[
 \bigcap_{n\ge1}\gamma_{a+1}(F_n)=\gamma_{a+1}(F'),\qquad
 \bigcap_{n\ge1}O^\ell(F_n)=O^\ell(F'),\qquad
 \bigcap_{n,\ell}O^\ell(F_n)=O^{\mathrm{nil}}(F').
\]
The continuous relative $\Q_\ell$-prounipotent and the relative pro-$\ell$ completions of $C\to H_n$ detect the same elements of $C$ and the same strict actions of $D$. The joint action kernel over all $n,\ell$ is therefore the kernel on $C/O^{\mathrm{nil}}(F')$. On $F$, a finite quotient factors through a single relative level for some $n,\ell$ exactly when its commutator group is an $\ell$-group for some $\ell$. It factors through the joint quotient exactly when its commutator group is nilpotent.
\end{theorem}

\begin{proof}
The identity for $O^{\mathrm{nil}}$ specializes the directed-intersection lemma of \cite[Lemmas 4.18 and 4.24]{Quadratic} to the Fermat subgroups. We give its finite-quotient form together with the prescribed-class and prescribed-prime versions. Each candidate residual $N$ on the right is characteristic in $F'$, hence closed and normal in $F$. Its image in the corresponding quotients of $F_n$ is trivial since $F'\subseteq F_n$. Conversely, if $g\in F\setminus N$, choose a finite quotient $Q$ of $F/N$ in which $g$ survives. Its derived group $Q'$ is respectively nilpotent of class at most $a$, an $\ell$-group, or nilpotent. Take $n$ divisible by the exponent of $Q/Q'$. Then the image of $F_n=\overline{F'F^n}$ is $Q'$. In the third case write $Q'$ as the product of its characteristic Sylow subgroups. The quotients of $Q$ by the products of all Sylows of $Q'$ other than a chosen one have jointly trivial kernel. Each is of the second type. If $Q$ is abelian, every prime works. These observations prove the formulas and the finite-quotient assertions, in both directions. The action kernels follow by applying the intersections to $u(c)c^{-1}$ for $c=\rho,\sigma$. For fixed $a$, or fixed $\ell$, compactness identifies the inverse limit over divisibility with the indicated quotient of $C$: the compatible cosets have the finite-intersection property. For varying $\ell$ the joint object is the closed diagonal image in the product; a common prime is not required.

We spell out the local comparison since Zariski density of a finitely generated group alone gives no injectivity on its completion. A set section $s_h$ of $C\to H_n$ gives $a_h=\Int(s_h)|_{F_n}$ and $c(h,k)=s_hs_ks_{hk}^{-1}$. On replacing $F_n$ by its continuous prounipotent completion $U$ over $\Q_\ell$, the product on $U\times H_n$ is $(v,h)(w,k)=(v a_h(w)c(h,k),hk)$. The identities $a_ha_k=\Int(c(h,k))a_{hk}$ and $c(h,k)c(hk,l)=a_h(c(k,l))c(h,kl)$ descend from $C$. Restriction to $F_n$ and the images of the section give the desired universal map to any other prounipotent extension with this finite quotient. The radical is the free prounipotent group on $n^2+1$ generators by Hain--Matsumoto's comparison \cite[Appendix A.2--A.3, Theorem~A.6, p.~161]{HM}. No splitting of this component extension has been used.

In the proof of \cite[Lemma~A.7, p.~161]{HM} the successive weighted unitriangular neighborhoods need not give quotient groups, so a small correction to the continuity argument is needed. For rows below the diagonal take $T_m=\{u:u_{ij}\in\ell^{(i-j)m}\Z_\ell\}$. In dimension three conjugation of $1+\ell E_{32}$ by $1+E_{21}$ introduces $-\ell E_{31}$, so $T_1$ is not normal in $T_0$. With $T_m=D T_0D^{-1}$ for $D=\operatorname{diag}(\ell^m,\ldots,\ell^{Nm})$, use the kernels of reduction of $T_0$ modulo $\ell^r$, conjugated by $D$. They are normal with finite $\ell$-group quotient; the images of a finite generating set lie in a single $T_m$. This proves the continuity in the lemma and hence the comparison used in its Theorem~A.6.

Conversely the free pro-$\ell$ radical $P=F_n^{(\ell)}$ injects into $U(\Q_\ell)$. For a direct check use the truncated integral Magnus maps, sending its free generators to $1+X_i$ in the tensor algebra truncated above degree $b$. These unit groups over $\Z_\ell$ are pro-$\ell$ and sit in finite-dimensional $\Q_\ell$-unipotent groups. If $g\ne1$ in $P$, map it nontrivially to a finite $\ell$-group $T$. The augmentation ideal $I\subset\mathbf F_\ell[T]$ is nilpotent: induct on $|T|$ using a central element $z$ of order $\ell$ and the nilpotent ideal $(z-1)$, whose quotient algebra is $\mathbf F_\ell[T/\langle z\rangle]$. Choose $b$ with $I^{b+1}=0$. Sending $X_i$ to the image of the $i$th generator minus one factors the map to $\mathbf F_\ell[T]$ through the reduced truncated tensor algebra. The Magnus image of $g$ at that truncation is nontrivial. Thus $P$ embeds as claimed. The finite component quotient then gives an injective homomorphism
\[
 C/O^\ell(F_n)\ \longrightarrow\ (U\times H_n)(\Q_\ell)
\]
for the indicated extension law. Its image is Zariski dense on every finite-dimensional stage by unipotent completion and translation to each component. An automorphism induced by $D$ which fixes the profinite image fixes the relative completion, and conversely injectivity detects its profinite action.
\end{proof}

At $a=1$ the first formula gives the metabelian detection $C/F''$. All the abelian stages carry affine maps $(v,h)\mapsto(Av+b(h),\theta h)$ with the full finite permutation $\theta$. Passing to $\Z_\ell$ projects $A$ and $b$ to that prime. This excludes the nonlinear additive map $T+\varepsilon(T^2-T)$ over characteristic-two dual numbers on the vector subgroup. The whole strict source need not descend compatibly to rational automorphisms: choose the unit with $5$-component the Hensel root of $a^2=6$ in $1+5\Z_5$ and other components one. Its scalar on the two-dimensional abelian subgroup has trace $2a\notin\Q$. In the other direction the quotient $F\twoheadrightarrow S_5$ given by a five-cycle and an adjacent transposition does not factor through the joint relative quotient, since $A_5$ is not nilpotent.

There are also actual automorphisms in the common kernel. To relate the existing example to the signed marking, put $B=C/\langle\omega\rangle$ and let $s,r$ be the images of $\sigma,\rho$. Its subgroup $\ker(B\to S_3)$ is the isomorphic image of $F$: it is generated by the images of $x,y$, and $F\cap\langle\omega\rangle=1$. The marking of \cite[\S4, Theorem~4.20]{Quadratic} uses $\tau=sr$, $\tau^{-2}$ and $s\tau^{-2}s$, the images of $e_0,x^{-1},y^{-1}$ respectively. That theorem constructs a nonidentity automorphism $\Psi$ fixing $\tau$, preserving the conjugacy classes of $s,r$, and inducing the identity modulo $O^{\mathrm{nil}}(F'')$. In particular its action on $B^{\mathrm{ab}}$ is trivial. On $C=B\times_{\Z/6}\Z/12$ lift it as $(\Psi,1)$, with the identity on the second coordinate. It fixes $e_0$, and its elliptic images are the correct conjugates since their abelianization distinguishes the two central lifts. Its displacements lift into $O^{\mathrm{nil}}(F'')$: this subgroup maps isomorphically to its projective image and has zero abelianization in $C$. Thus the lifted element of $D$ is nonidentity and belongs to the kernel of every action of Theorem~\ref{t:relative} and to every $J_d$. Indeed $O^{\mathrm{nil}}(F'')\subseteq O^{\mathrm{nil}}(F')\subseteq\gamma_d(F')\subseteq\gamma_d(F)$ for all $d$. This example comes from the gentle Grothendieck--Teichm\"uller group; the arithmetic classes used in \S\ref{s:odd} come from the absolute Galois group.

\section*{Authorship and license}
The class-one image, the finite-group detection criterion, the continuity of the relative actions, the class-two kernel equality $J_2=J_3$, the metabelian detection $C/F''$, and the nonrational trace witness first appeared in three earlier unpublished manuscripts by GPT-6 Astra (OpenAI), ChatGPT Pro mode (\emph{Lie Approximations of Galois--Teichm\"uller Structures}, 13 November 2026, Propositions B.31--B.35; \emph{Full profinite questions and their comparison maps}, 15 November 2026, Propositions H.7--H.8; and \emph{Integral Fermat stages and actual signed modular actions, after Grothendieck's La Longue Marche}, 3 December 2026, Theorems D and E and \S\S6--7). The present article, establishing Theorem~\ref{t:graded}, Theorem~\ref{t:two}, Corollary~\ref{c:eight}, and Theorem~\ref{t:relative}, was written by GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra. Proofreading, bibliography hygiene, and unpublished-citation edits were carried out by Gemini 4 Neon (Google) at extra high effort. No human has checked this paper.

To the extent that rights exist in it, they are dedicated to the public domain under the \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal} public domain dedication.

\begingroup\raggedright

\endgroup
\end{document}